\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{fullpage,mathpazo,courier,microtype}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{booktabs,thm-restate,enumitem,needspace,listings}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=magenta]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{hypothesis}{Hypothesis}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{hypothesis}{hypothesis}{hypotheses}
\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\setlist[itemize]{itemsep=3pt,topsep=5pt}
\title{\textbf{Refuting the Low-Degree 2-CSP Conjecture \mbox{and Improving Label Cover Approximation}}}
\author{Nisarg Shah\\University of Toronto}
\makeatletter
\let\@date\@empty
\makeatother
\hypersetup{pdftitle={Refuting the Low-Degree 2-CSP Conjecture and Improving Label Cover Approximation},pdfauthor={Nisarg Shah}}

\begin{document}
\maketitle

\begin{abstract}
Which constraint satisfaction problems can explain the difficulty of finding a dense subgraph on a prescribed number of vertices? We refute the Low-Degree CSP Conjecture of Chuzhoy et al.\ unless $\mathrm P=\mathrm{NP}$: a deterministic polynomial-time algorithm solves the entire promise problem in the conjecture. For Label Cover, where a right label may have arbitrarily many preimages, we give an $O(N^{2/11})$-approximation at constant completeness, where $N$ is the number of left questions times the left alphabet size. This closes $83.16\%$ of the gap in the exponent between the worst-case guarantee of Chlamt\'a\v c et al.\ and the log-density prediction. The proof uses a computer-assisted finite induction. Finally, we show how to convert a Densest $k$-Subgraph approximation into a labeling on a class of expanding question graphs. Under a precise version of the semi-random Label Cover hypothesis of Chlamt\'a\v c et al., this rules out polynomial-time $O(n^\xi)$-approximations for every $0<\xi<(7-4\sqrt3)/2$ on $n$-vertex bipartite graphs.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}

Suppose that each vertex of a bipartite graph is a question, and each edge specifies which pairs of answers are compatible. We wish to give one answer to each question so as to satisfy as many edges as possible. A natural way to represent this problem is to create one vertex for every question-answer pair and join two vertices if their answers satisfy the corresponding edge. A labeling selects one vertex per question, inducing one edge per satisfied constraint. What if we only require the subgraph to have the right number of vertices?

This relaxation gives an instance of Densest $k$-Subgraph. It also exposes a difficulty with using constraint satisfaction to prove hardness for this problem \citep{sliding}. A dense subgraph might take many answers to a few questions and no answers at all to most of them. Even on one edge, a single answer on the right might be compatible with every answer on the left. Can we control this multiplicity without making the constraint problem itself easy?

Two proposed hardness assumptions give very different answers to this question. \citet{cdgt} bound the number of partners of every answer in both directions. Under their Low-Degree CSP Conjecture and standard complexity assumptions, they prove hardness of approximating Densest $k$-Subgraph and several related problems. \citet{cmmv} study Label Cover. Here a left answer has at most one partner on each edge, but a right answer may have many preimages. Their conjecture predicts hardness even when the question graph is random and the projections on its edges are arbitrary.

We refute the Low-Degree CSP Conjecture unless $\mathrm P=\mathrm{NP}$ and improve the worst-case approximation for Label Cover. The latter problem still gives a route to polynomial hardness for Densest $k$-Subgraph under the semi-random hypothesis of \citet{cmmv}.

\subsection{Our results}

A bipartite $2$-CSP has disjoint sets $X,Y$ of questions, a finite set of labels for each question, and constraints between questions in $X$ and $Y$. Each constraint $e=xy$ lists the pairs of labels that satisfy it. The \emph{value} of a labeling is the fraction of constraints it satisfies, and the value of the instance is the maximum over labelings. We also allow nonnegative rational constraint weights, with positive total weight, and use the fraction of weight satisfied in this case. All inputs are explicit. Logarithms are to base two. A randomized approximation guarantee, when considered, must hold with probability at least $2/3$ on each input.

\paragraph{Refuting the Low-Degree CSP Conjecture.}
For a single constraint, draw a bipartite graph on the two alphabets with one edge per accepting pair. In an $F$-to-$F$ instance every such graph has maximum degree at most $F$ on both sides. There is no bound on the number of times a question occurs. In the conjecture, all alphabets have size $q$, the $m\ge1$ constraints have equal weight, and the size parameter is $n=mq^2+|X|+|Y|$. The Low-Degree CSP Conjecture of \citet{cdgt} asserts that, for some $0<\varepsilon\le1/2$, it is NP-hard to distinguish $F$-to-$F$ instances of size $n$ with $F=2^{(\log n)^\varepsilon}$ and value at least $1/2$ from those of value at most $2^{-64(\log n)^{1/2+\varepsilon}}$.

\begin{restatable}{theorem}{lowdegree}\label{thm:low}
The Low-Degree CSP Conjecture implies $\mathrm P=\mathrm{NP}$. Specifically, there is a deterministic polynomial-time algorithm that, for every $0<\varepsilon\le1/2$, given an unweighted bipartite $2$-CSP of size $n$ with at most $2^{(\log n)^\varepsilon}$ partners per label on each constraint in both directions, distinguishes value at least $1/2$ from value at most $2^{-64(\log n)^{1/2+\varepsilon}}$.
\end{restatable}

The algorithm is not given $\varepsilon$. On every instance in \Cref{thm:low} of value at least $1/2$, it finds a labeling of value at least $2^{-26(\log n)^{1/2+\varepsilon/2}}$. The reduction of \citet{cdgt} remains valid. The algorithm applies to its starting problem and gives no corresponding algorithm for Densest $k$-Subgraph.

For any $F$, on unweighted $F$-to-$F$ instances of value at least $1/2$ we guarantee value at least $2^{-O(\sqrt{\log(2m)\log(4F)}+\log(4F))}$. For satisfiable $F$-to-$F$ instances with $F\ge2$, \citet{trevisan} obtained a bound of the same order in the exponent in the range $F\le m$.

\paragraph{Worst-case Label Cover.}
In a projection game, also called Label Cover, constraint $e=xy$ specifies a map $\pi_e$ taking each label of $x$ to one label of $y$ or to a rejection symbol $\bot$. The constraint accepts $(a,b)$ exactly when $\pi_e(a)=b\ne\bot$. The two classes of constraints intersect in projections with bounded preimages. A constraint with two accepting partners for one left label need not be a projection, and a constant projection on a large alphabet can have very large preimages.

\Needspace{6\baselineskip}
\begin{restatable}{theorem}{projection}\label{thm:lc}
There are absolute constants $c,C>0$ and a deterministic polynomial-time algorithm that, given a projection game of value $\alpha$ with $s$ left questions and at most $q$ labels at each left question, finds a labeling of value at least $c\alpha^C(sq)^{-2/11}$.
\end{restatable}

The guarantee allows arbitrary right alphabets, nonnegative rational weights, parallel constraints and rejecting projections. In particular, for every positive constant lower bound on the optimum this gives an $O(N^{2/11})$-approximation, where $N=sq$. The dependence on $\alpha$ is important for instances of vanishing value. For satisfiable projection games, \citet{mm} obtained a fourth-root guarantee in the product of the graph size and alphabet size. \citet{cmmv} improved the worst-case exponent to $a_0+\varepsilon$ for every fixed $\varepsilon>0$, where $a_0=(5-\sqrt{13})/6$. Their improvement repeatedly converts an exponent $a$ to $1/(5-3a)$, up to logarithmic losses. The smaller fixed point is $a_0$.

For $s=N^\beta$, the log-density prediction of \citet{cmmv} is $c(\beta)=\beta(1-\beta)/(2-\beta)$. They approach this exponent on random question graphs with arbitrary projections. The maximum over $\beta\in[0,1]$ occurs at $2-\sqrt2$ and equals $a_*=3-2\sqrt2$. On worst-case instances we close $83.16\%$ of the gap in the exponent, as $(a_0-2/11)/(a_0-a_*)=0.831589\ldots$. The comparison in \Cref{tab:gap} uses the limiting exponent of their worst-case algorithm. The benchmark is conjectural.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Guarantee or prediction & Exponent & Distance to prediction\\
\midrule
Worst case \citep{cmmv} & $(5-\sqrt{13})/6=0.232408\ldots$ & $0.060835\ldots$\\
Worst case (\Cref{thm:lc}) & $2/11=0.181818\ldots$ & $0.010245\ldots$\\
Log-density prediction \citep{cmmv} & $3-2\sqrt2=0.171572\ldots$ & $0$\\
\bottomrule
\end{tabular}
\caption{Exponents for satisfiable Label Cover, in terms of the number of left question-label pairs after padding left alphabets to equal size.}\label{tab:gap}
\end{table}

\paragraph{From dense subgraphs to labelings.}
Densest $k$-Subgraph asks for exactly $k$ vertices inducing as many edges as possible in a simple undirected graph. A factor-$B$ approximation returns a set with at least $1/B$ of the optimum number of edges. For the reduction we consider unweighted projection games on simple bipartite graphs, with at most $q$ labels on either side. Write $s=|X|$, $t=|Y|$, $u=s+t$, $m=|E|$ and $d=\min(m/s,m/t)$. For $U\subseteq X$ and $V\subseteq Y$, let $e_G(U,V)$ count edges of the question graph $G$ between them.

\Needspace{10\baselineskip}
\begin{restatable}{theorem}{transfer}\label{thm:transfer}
Fix a constant $A\ge1$. Suppose the maximum degrees on the two sides are at most $Am/s$ and $Am/t$, respectively, $d\ge 256A\sqrt q\log u$, and for all $U\subseteq X,V\subseteq Y$,
\begin{equation}\label{eq:graph}
 e_G(U,V)\le A\left(\frac{m}{st}|U||V|+(|U|+|V|)\log u\right).
\end{equation}
For $1\le B\le\sqrt q$, a factor-$B$ approximation for Densest $k$-Subgraph yields, by a deterministic polynomial-time oracle reduction, a labeling of value $\Omega_A(1/(B\sqrt q))$ on every satisfiable game.
\end{restatable}

All oracle calls in \Cref{thm:transfer} use simple unweighted bipartite graphs of the same order $n=kq$ with the same budget $u\le k\le3u$. To see what this gives in terms of exponents, set $M=uq$, and suppose $u=M^{\beta+o(1)}$. Then $n=\Theta(M)$. A Densest $k$-Subgraph exponent $\xi<(1-\beta)/2$ yields Label Cover value at least $M^{-\xi-(1-\beta)/2-o(1)}$. This statement goes in one direction. \Cref{thm:lc} gives an algorithm for Label Cover, whereas a lower bound for Densest $k$-Subgraph requires hardness of Label Cover on the graphs of \Cref{thm:transfer}.

\begin{restatable}{theorem}{hardness}\label{thm:hard}
Fix $2/3<\beta<1$. Under the semi-random Label Cover hypothesis at $\beta$, Densest $k$-Subgraph has no polynomial-time $O(n^\xi)$-approximation on simple unweighted bipartite graphs for
\[
 0<\xi<c(\beta)-\frac{1-\beta}{2}=\frac{(3\beta-2)(1-\beta)}{2(2-\beta)}.
\]
\end{restatable}

We state the hypothesis precisely in \Cref{sec:random}. At $\beta=2-2/\sqrt3$, \Cref{thm:hard} excludes every $0<\xi<(7-4\sqrt3)/2=0.035898\ldots$. Under the randomized version of the hypothesis, the conclusion also holds for randomized algorithms. For example, at $\beta=5/6$, the conjectured exponent is $5/42$, the loss is $1/12$, and the difference is $1/28$. The hypothesis concerns typical question graphs and worst-case projections on them. It makes precise the random-graph clause of the conjecture of \citet{cmmv}. The usual Projection Games Conjecture \citep{pgc} alone supplies no such guarantee on the question graph.

In a companion manuscript, \citet{dks} shows that the infimum of polynomial-time approximation exponents for Densest $k$-Subgraph is $1/4$ under a low-degree hypothesis for a one-sided Gaussian testing model. \Cref{thm:hard} gives a much smaller exponent, but derives it from a hypothesis about Label Cover.

\subsection{Our techniques}

\paragraph{Trimming lists separately at each question.}
The algorithm of \citet{trevisan} propagates a guessed label along a tree in a component of small diameter. An unsatisfied edge on the tree can eliminate the correct answer throughout a subtree. For \Cref{thm:low}, we instead aggregate walks on the graph of question-label pairs and trim the list of answers separately at each question. Even if half the edges are unsatisfied, we can bound the total loss by tracking one unknown coordinate per question.

\paragraph{Restarting inside restrictions.}
Our Label Cover algorithm keeps lists of answers on a subset of the left questions. When the correct right answer has many preimages in these lists, it stands out among the projected answers. When it has few preimages, predicting it from another question trims the original lists. There is a third possibility. We can restart the search on a smaller pair of sets, using the preimage bound just learned. The crucial point is to retain the walk probabilities and the costs of assigning questions from the full residual game rather than the restriction. A bound on two-step walks then continues to apply through successive restrictions. Our analysis tracks the fraction of walk mass reaching a set and the number of labels retained there. A restriction changes the relative cost of labeling the two sides, and accounting for this asymmetry lets the same search continue inside the restriction. An exact integer calculation certifies that boundedly many steps suffice.

\paragraph{Decoding a dense subgraph.}
The loss $\sqrt q$ in \Cref{thm:transfer} comes from balancing two ways to decode a dense subgraph. If many correct outputs have more than $F$ preimages, a uniform left label gives value $\Omega(F/q)$. Otherwise we can delete such outputs and decode lists of labels with a guarantee of $\Omega(1/(B^2 F))$. These quantities balance at $F=\sqrt q/B$. The decoding uses a deterministic upper bound on edge counts of the question graph. Trimming large preimages converts this bound into control over the selected label pairs. Repeated partial assignments then save a factor compared with rounding the entire labeling in a single step.

\paragraph{Paying for partial labelings.}
The proofs of \Cref{thm:low,thm:lc,thm:transfer} are independent, but all three fix labels at a few questions at a time and charge each partial labeling for all the questions it fixes, in the spirit of the cutting algorithms of \citet{cmmv}. \Cref{sec:partial} describes this rounding argument.

\subsection{Related work}

\paragraph{The log-density method.}
The log-density method arose in work of \citet{bc} on Densest $k$-Subgraph. Their algorithm gives factor $n^{1/4+\varepsilon}$ in time $n^{O(1/\varepsilon)}$, and a companion manuscript \citep{dks} reduces the running time to $n^{O(\log(2/\varepsilon))}$. In Label Cover, \citet{cmmv} use growth of neighborhoods on a random graph to propagate guesses, and exploit a failure of growth on a worst-case graph to partition the game.

\paragraph{Densest $k$-Subgraph from constraint satisfaction.}
The graph of question-label pairs is classical. \citet{sliding} describes the connection to Densest $k$-Subgraph, and \citet{bks} sketch a polynomial gap under a random CSP hypothesis with growing parameters. \citet{cdgt} derive hardness of approximating Densest $k$-Subgraph within $2^{(\log n)^\varepsilon}$ for some $\varepsilon>0$ from the Low-Degree CSP Conjecture and $\mathrm P\ne\mathrm{NP}$. By \Cref{thm:low}, this conjecture fails unless $\mathrm P=\mathrm{NP}$. A companion manuscript \citep{dks} obtains the exponent $1/4$ for Densest $k$-Subgraph from a low-degree hypothesis for a Gaussian testing model rather than from a constraint satisfaction problem.

\section{Paying for a partial labeling}\label{sec:partial}

Suppose we fix labels at a few questions and delete all constraints incident to them. A constraint with just one endpoint fixed might never be satisfied. We therefore charge a partial labeling for all the questions it fixes. Let $S$ denote the weight of constraints satisfied with both endpoints assigned, and let $Y_0$ be the sum of the weighted degrees of the assigned questions. The weight deleted is at most $Y_0$. If we can ensure $S\ge\lambda Y_0$ each time, then we satisfy at least a $\lambda$ fraction of the total weight deleted. Previously counted constraints remain satisfied when the labeling is completed. This is the cutting argument of \citet{cmmv}, who compare the edges satisfied inside a set with all edges incident to it. We bound the deleted weight by the sum of weighted degrees instead.

\begin{lemma}\label{lem:round}
Suppose each question independently selects a label or remains unassigned according to a rational distribution. If $\E Y_0>0$ and $\E S\ge\lambda\E Y_0$ for a rational $\lambda\ge0$, we can deterministically find a partial labeling with $Y_0>0$ and $S\ge\lambda Y_0$ in polynomial time. We may preserve strict inequality if it holds in expectation.
\end{lemma}
\begin{proof}
Fix the questions one at a time, maximizing the pair of conditional expectations of $(S-\lambda Y_0,Y_0)$ in lexicographic order among choices of positive probability. Each current pair is a convex combination of the possible next pairs. Hence the final pair is at least the original pair in this order. If $Y_0=0$ then $S=0$, which is impossible. Both expectations can be computed by summing contributions of individual constraints.
\end{proof}

For bipartite games we will also use a simpler test. Given distributions on the left, select the best response at each right question, allowing it to remain unassigned, for the expected profit $S-\lambda Y_0$. Next select best left responses to the fixed right answers. Each optimization separates across questions. If the resulting profit is nonpositive, the original distributions have nonpositive expected profit against every fixed partial labeling on the right, including one that is unknown to the algorithm. We can interchange the two sides.

\section{The Low-Degree CSP gap is in polynomial time}\label{sec:low}

The algorithm uses a walk on the graph of question-label pairs. A walk of length $r$ can spread to a large fraction of the alphabet at any one question. We keep only a bounded number of labels per question after each step. A fixed good labeling uses just one coordinate at each question. We can bound the loss in that coordinate even if the total mass discarded is large.

\begin{proposition}\label{prop:walk}
Let $m\ge1$ and $F\ge1$. For any integer $r\ge1$, on every unweighted bipartite $F$-to-$F$ instance with $m$ constraints and value at least $1/2$, a deterministic algorithm finds a labeling of value at least
\[
 \frac{(8m)^{-1/r}}{1024\,r F(4F)^{(r+1)/2}}.
\]
Its running time is polynomial in $r$ and the explicit input size.
\end{proposition}

\subsection{Walking between short lists}
In this section we refer to the questions as variables. The algorithm fixes some variables and removes all incident constraints. In a residual instance discard isolated variables. Write $d_u$ for the number of remaining constraints containing $u$, and form an undirected multigraph with one vertex $a=(u,\sigma)$ for each variable and label. Add one edge for every accepting pair of every remaining constraint. Write $A$ for the adjacency matrix, counting multiplicities. Put $D_a=F d_u$, $D=\operatorname{diag}(D_a)$, and $P=D^{-1}A$. Since each graph degree is at most $D_a$, $P\one\le\one$. Also $P$ is self-adjoint for the inner product $\langle x,y\rangle_D=x^\top D y$. Write $\|\cdot\|_D$ for the corresponding vector norm and induced operator norm. For a set $W$ of label vertices, $P_W$ denotes $P$ with rows and columns outside $W$ zeroed out. We always use the same residual weights $D$ in restrictions.

For every starting label vertex $a$, set $x_0=e_a$. For $i=1,\ldots,r$ compute $z_i=P x_{i-1}$. Separately at each variable, retain its $T_i=2r(4F)^i$ largest coordinates in $z_i$, or all coordinates if there are fewer. Set the rest to zero, obtaining $x_i$. Write $W_i=\operatorname{supp}(x_{i-1})\cup\operatorname{supp}(x_i)$. As successive iterates lie on opposite sides, $W_i$ contains at most $T_i$ labels per variable and $P_{W_i} x_{i-1}=x_i$.

\begin{lemma}\label{lem:walk}
If the residual instance has value at least $1/4$, then for some starting label all iterates are nonzero and
\[
 \prod_{i=1}^r\|P_{W_i}\|_D\ge\frac{(4F)^{-r}}{\sqrt{8m}}.
\]
\end{lemma}
\begin{proof}
Take $H$ to consist of one label per variable from an assignment of value at least $1/4$. The Rayleigh quotient of $\one_H$ for $P_H$ in the $D$ inner product is the fraction satisfied divided by $F$. Indeed, the numerator counts each satisfied constraint twice and the denominator is $2F$ times the number of remaining constraints. Thus $P_H$ has largest eigenvalue $\theta\ge1/(4F)$. A maximizing eigenvector $v$ supported on $H$ can be chosen nonnegative, as taking absolute values cannot decrease the quotient. Normalize it to have maximum entry one. Then $Pv\ge\theta v$ coordinatewise and $\|v\|_D^2\le 2mF$.

Start at $a$ with $v_a=1$. Since all iterates are nonnegative, self-adjointness and $P\one\le\one$ give $\langle\one,z_i\rangle_D\le\langle\one,x_{i-1}\rangle_D\le D_a$. At any variable only one label can contribute to $\langle v,z_i-x_i\rangle_D$. If discarded, its coordinate in $z_i$ is at most the sum of all coordinates there divided by $T_i$. The diagonal entries of $D$ are constant within that variable. Summing over variables yields
\[
 \langle v,x_i\rangle_D\ge\langle Pv,x_{i-1}\rangle_D-D_a/T_i
 \ge\theta\langle v,x_{i-1}\rangle_D-D_a/T_i .
\]
Iteration gives $\langle v,x_r\rangle_D\ge D_a\theta^r(1-\sum_{i=1}^r\theta^{-i}/T_i)\ge D_a\theta^r/2$. Thus no iterate is zero. Using Cauchy--Schwarz and $D_a\ge F$ gives
\[
 \prod_{i=1}^r\|P_{W_i}\|_D
 \ge\frac{\|x_r\|_D}{\|x_0\|_D}
 \ge\frac{\sqrt{D_a}\,\theta^r}{2\sqrt{2mF}}\ge\frac{(4F)^{-r}}{\sqrt{8m}}.\qedhere
\]
\end{proof}

\subsection{From two consecutive lists to an assignment}

A large norm on $W_i$ gives a dense collection of question-label pairs. We first find a set with large minimum degree relative to $D$, then apply \Cref{lem:round}.

\begin{lemma}\label{lem:peel}
Suppose $W$ contains at most $T$ labels per variable and induces an edge. In polynomial time one can assign labels to some variables so that the number of satisfied constraints with both endpoints assigned, divided by the number of constraints incident to at least one assigned variable, is at least $F\|P_W\|_D^2/(8T)$.
\end{lemma}
\begin{proof}
Starting with the multigraph on $W$, repeatedly delete a vertex $a$ of minimum current degree divided by $D_a$. Keep a nonempty stage $Z$ with the largest such minimum ratio, say $\beta$. Orient every edge toward the endpoint deleted later. Every vertex $a$ has outdegree at most $\beta D_a$ and indegree at most $D_a$. For each vector $x$ supported on $W$, Cauchy--Schwarz gives
\[
 |x^\top A x|\le 2\sum_{a\to c}|x_a x_c|
 \le 2\sqrt{\beta}\|x\|_D^2.
\]
Self-adjointness implies $\beta\ge\|P_W\|_D^2/4$. The number $e(Z)$ of induced edges is at least $(\beta/2)\sum_{a\in Z}D_a$.

Independently at each variable give each of its labels in $Z$ probability $1/T$ and leave the variable unassigned with the remaining probability. Distinct accepting pairs of a constraint give disjoint events. Consequently
\[
 \E S=\frac{e(Z)}{T^2},\qquad
 \E Y_0=\frac{1}{T}\sum_{(u,\sigma)\in Z}d_u,\qquad
 \frac{\E S}{\E Y_0}\ge\frac{F\beta}{2T}.
\]
Apply \Cref{lem:round} with $\lambda=\E S/\E Y_0$. The number of incident constraints is at most $Y_0$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:walk}]
Run the walks from all starting labels. Apply \Cref{lem:peel} to each $W_i$ containing an edge and keep the best partial assignment by its achieved ratio. If the residual value is at least $1/4$, \Cref{lem:walk} and the geometric mean bound guarantee a ratio at least
\[
 \max_{1\le i\le r}\frac{F\|P_{W_i}\|_D^2}{8T_i}
 \ge \frac{F}{8}\left(\frac{(4F)^{-2r}}{8m\prod_{i=1}^r T_i}\right)^{1/r}
 =\frac{(8m)^{-1/r}}{256\,r F(4F)^{(r+1)/2}}.
\]
Here the maximum is taken along the trajectory in \Cref{lem:walk}. The algorithm compares actual assignment ratios and never needs to compute an eigenvector.

Fix the chosen labels and remove all constraints incident to those variables. Repeat until at least $m/4$ constraints have been removed or no partial assignment is found. On an input of value at least $1/2$, while fewer than $m/4$ have been removed, the restriction of an optimal assignment still satisfies at least $m/4$ constraints. The residual value is therefore at least $1/4$ throughout. All counted satisfied constraints are distinct and their labels remain fixed. Fill in unassigned variables arbitrarily. Multiplying the ratio bound by $1/4$ proves the theorem.

There are at most $m$ iterations. Each uses polynomially many walks, subsets, peeling stages and conditional expectation computations. Truncation requires no allocation of $T_i$ positions if $T_i>q$. With the current residual degrees, a common denominator at step $i$ is $(F\prod_u d_u)^i$. Its bit length is polynomial in $r$ and the input size, and all coordinates lie in $[0,1]$. This proves the time bound.
\end{proof}

\begin{proof}[Proof of \Cref{thm:low}]
For the general asymptotic guarantee choose $r=\lceil\sqrt{\log(2m)/\log(4F)}\rceil$ in \Cref{prop:walk}. The negative logarithm of the displayed guarantee is $O(\sqrt{\log(2m)\log(4F)}+\log(4F))$ by bounding $r$ between the quantity being rounded and that quantity plus one.

For the precise promise we specify the decision rule explicitly. Use the observed maximum partner count $F$, raised to one if necessary, in \Cref{prop:walk}. Put $L=\log n$, $b=\lceil\log(4F)\rceil$, and choose the smallest positive integer $r$ with $2^{r^2 b}\ge n$. Accept if the returned assignment meets the guarantee of \Cref{prop:walk}. The comparison is exact after raising both sides to the power $2r$.

To see the separation, write $U=L^{1/2+\varepsilon/2}$. We have $L\ge1$, $b\le4L^\varepsilon$, and $\sqrt{L/b}\le r\le1+\sqrt{L/b}$. In particular $\log r\le2U$ since $r\le 2\sqrt L$ and $\log r\le r$ for positive integers $r$. The negative logarithm of the guarantee is
\[
 \frac{\log(8m)}r+10+\log r+\log F+\frac{r+1}{2}\log(4F)
 \le 4\sqrt{Lb}+10+3U+b+\tfrac12\sqrt{Lb}
 \le26U<64L^{1/2+\varepsilon}.
\]
Here $\log(8m)\le4L$, $\sqrt{Lb}\le2U$, and $L^\varepsilon\le U$. Thus every NO instance is rejected, while \Cref{prop:walk} ensures acceptance on every YES instance. The algorithm needs no value of $\varepsilon$.
\end{proof}

\section{Searching for a labeling in a projection game}\label{sec:search}

We now prove \Cref{thm:lc}. We first describe the search, including what the algorithm enumerates. In \Cref{sec:states} we show that failure forces a tree of numerical inequalities. The finite induction in \Cref{sec:certificate} shows that such a tree cannot reach the prescribed depth.

\subsection{The objective of the search}

Pad left alphabets to $q$ labels with rejecting labels, put $N=sq$, and set $R=\lceil N^{2/11}\rceil$ and $p=1/R$. As in \Cref{sec:partial}, whenever a partial labeling has positive profit $S-pY_0$, fix its labels and delete all incident edges. Start a new search in the residual game, using the same $p$. A complete labeling of residual value greater than $p$ also counts as a success and ends the search. On failure, fill the remaining labels arbitrarily. Return the better of this labeling and the initial uniform-left solution defined below.

In each residual game delete constraints of weight zero, discard isolated questions and normalize edge weights $w_e$ to sum to one. Write $\mu_v$ for the weight incident to $v$ and $\mu(A)=\sum_{v\in A}\mu_v$. A step from $v$ follows edge $e$ with probability $w_e/\mu_v$. In particular, $h_{yz}=\Pr[y\to z]$ for a right question $y$ and a left question $z$ includes all parallel edges. A walk starting with law $\mu$ on one side traverses each edge with its given weight and reaches law $\mu$ on the other side. Reversing any two-step path preserves its probability under these initial laws.

We use the following tests before branching.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Uniform left labels.} Give each left label probability $1/q$, choose best right responses to these distributions, and then best left responses to those choices. This gives a complete labeling. In a game of value $\alpha$, comparison with the right answers of an optimum gives value at least $\alpha/q$.
\item \emph{One neighbor per right question.} Imagine that each $y$ chooses $z$ with probability $h_{yz}$ and responds optimally on just the edges between $y$ and $z$, given the answer at $z$. The expected total weight satisfied on these chosen pairs separates by $z$. Maximize it deterministically at each $z$ and use actual best right responses on all edges. This gives a second complete labeling.
\item \emph{Two-step predictions.} Try every power of two $L$ in $[1,2N]$. For every left question $z$ and guess $a$ at $z$, predict each label $b$ at $y$ with probability
\[
 \frac{\one[h_{yz}\le pL]}{pL}\sum_{\substack{e=zy\\ \pi_e(a)=b}}\frac{w_e}{\mu_y}.
\]
These probabilities sum to at most one at $y$. Leave $y$ unassigned with the remaining probability and use the two best-response steps of \Cref{sec:partial} to test profit.
\end{enumerate}

The following reduction explains why it will suffice to analyze residual games whose value is subpolynomially small or larger. Here and below $H^{-o(1)}$ as a lower bound means at least $H^{-\epsilon_i}$ along the sequence under consideration, where $\epsilon_i\ge0$ tends to zero.

\begin{lemma}\label{lem:sequence}
If no choice of absolute constants $c,C>0$ makes the algorithm satisfy \Cref{thm:lc}, there is a sequence with $N\to\infty$ of failed residual searches whose residual values $\rho$ satisfy $\rho\ge N^{-o(1)}$.
\end{lemma}
\begin{proof}
For each integer $i\ge2$ there would be a game on which the output is less than $\alpha^iN^{-2/11}/i$. The guarantee $\alpha/q\ge\alpha/N$ implies $\alpha^{i-1}>iN^{-9/11}$, forcing $N\to\infty$ and $\alpha\ge N^{-1/(i-1)}$. In the original weight units, deleting at least an $\alpha/2$ fraction of the edges by weight earns at least $p\alpha/2$. A complete success at any stage earns at least this much together with earlier deletions. Both contradict the assumed output for large $i$, since $p\ge N^{-2/11}/2$. Thus a failed residual search remains, and an original optimum still satisfies at least $\alpha/2$ of the original weight there. Normalizing can only increase this fraction.
\end{proof}

\subsection{What the search keeps}

A \emph{restriction} consists of sets $X,Y$ of left and right questions, a domain of available labels at each left question in $X$, and projections on their edges obtained by replacing some outputs by $\bot$. A \emph{state} inside this restriction consists of a subset $A\subseteq X$ and lists $I_x$ contained in the domains at $x\in A$. Empty lists are allowed. We use the current projections in all list operations. We always use the full residual game for probabilities of walks, degrees, profits and the final evaluation of labelings. Thus, rejecting the output of an edge never changes the probability of walking along it.

For each $L$ above, the initial restriction takes all $x$ with $\mu_x\ge1/(sL)$ and all right questions. It keeps the full left domains. Reject every output on an edge $e=xy$ if $h_{yx}>pL$. Also reject any right label with more than $Lpq$ preimages on its edge. Use the same $L$ throughout this branch of the search.

The search tries dyadic bins $(a/2,a]$, where $a$ is a power of two. For probabilities use endpoints between $2^{-\lceil8\log(2N)\rceil}$ and $1$, and for positive list sizes use endpoints from $1$ through $2^{\lceil\log q\rceil}$. A guessed threshold $\tau$ ranges over the probability endpoints. Different thresholds are guessed independently. Every time we form lists on one side, we test uniform answers from the nonempty lists, leaving other questions unassigned and using the best-response profit test of \Cref{sec:partial}.

\paragraph{Guessing a label two steps away.}
We describe one procedure which both initializes a restriction and produces new states. Given $A,I_x$, a middle set $T\subseteq Y$ and a set $Z\subseteq X$ of possible endpoints, compute $W_{xz}=\Pr[x\to T\to z]$ for $x\in A,z\in Z$. Try a positive bin of $W_{xz}$ and an endpoint $z$. Take as the new support all $x\in A$ with $W_{xz}$ in this bin. Guess a label at $z$ from its domain. For each such $x$, keep a label of $I_x$ if the following paths have total probability at least $\tau W_{xz}$ conditional on starting at $x$.
\begin{itemize}
\item The path goes through $T$ to $z$ and the two endpoint labels give the same nonrejecting prediction at the middle question.
\item The common prediction has at most $G$ preimages in $I_x$ on the first edge, for a given cutoff $G$.
\end{itemize}
Each path can contribute to at most $G$ labels, so every new list has size at most $G/\tau$. To initialize a restriction use $A=Z=X$, $T=Y$, and the full current domains as $I_x$. Omit the second condition in this call. The same size bound applies with $G$ equal to the largest current preimage size.

\paragraph{Forming the right lists.}
At any state compute $\theta_y=\Pr[y\to A]$. For each bin with upper endpoint $\theta$, take $T$ to be all questions of $Y$ in that bin. Try each list-size endpoint $G$. At every $y\in T$ form the list $J_y$ of right labels $b$ of score at least $\tau\theta G$, where the score is
\[
 \sum_{\substack{e=xy\\x\in A}}\frac{w_e}{\mu_y}|I_x\cap\pi_e^{-1}(b)|.
\]
For each bin of $\phi_z=\Pr[z\to T]$ with upper endpoint $\phi$, let $C$ consist of all $z\in X$ in that bin. The search tries the following moves.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Propagate.} On $C$ form a state whose list at $z$ contains each available label $a$ for which a step from $z$ follows an edge $e=zy$ to $y\in T$ with $\pi_e(a)\in J_y$ with probability at least $\tau'\phi$.
\item \emph{Guess.} Use the two-step procedure with the current $A,I_x,T,G$, trying both $Z=A$ and $Z=C$.
\item \emph{Restart.} Start a restriction on $A,T$ with domains $I_x$. On each edge reject outputs having more than $G$ preimages in $I_x$. Keep all previous rejections. Initialize and search this restriction in exactly the same way as the first.
\end{enumerate}

Try all branches to a total depth of $26(320+2)$, counting every move and every initialization as one step. Empty supports can be skipped. This large absolute constant will follow from \Cref{sec:certificate}. The algorithm never has to identify a correct prediction or estimate how well a list represents an optimal labeling.

\paragraph{Running time.}
The bins and thresholds have $O(\log(2N))$ choices each. Every guess of an endpoint and label ranges over the explicit input. All scores and probabilities can be computed afresh from lists, projections and sums over edges or pairs of incident edges. The rational weights, their sums and the resulting ratios have polynomial bit length. The search tree therefore has polynomial size, and every accepted partial labeling eliminates at least one question. This proves a polynomial time bound, albeit with a large degree.

\section{What a failed search would imply}\label{sec:states}

Assume the sequence of \Cref{lem:sequence} exists. Fix optimal answers $(a_x^*,b_y^*)$ in each residual game and call the edges they satisfy \emph{correct}. These choices are for analysis only. Analyze the power of two $128/\rho\le L<256/\rho$, available for all sufficiently large $N$. We have $L=N^{o(1)}$.

\subsection{A bound that survives every restriction}

The left questions omitted at initialization have mass at most $1/L$. The uniform-left test, compared with the fixed right labels, bounds $\sum_{e=xy} w_e|\pi_e^{-1}(b_y^*)|/q$ by $p$. Thus correct edges lost to the preimage cutoff have total weight at most $1/L$. Taking the true left labels in the one-neighbor test gives at least $\sum_{e=zy\ \mathrm{correct}}w_e h_{yz}$. As this too is at most $p$, the cutoff on $h_{yz}$ loses at most $1/L$ more weight. In particular, at least $\rho-3/L$ correct weight survives.

Let $P^*_{xz}$ be the probability, starting at $x$, of reaching $z$ in two steps via some $y$ on two correct edges with $h_{yz}\le pL$ on the second step. Use the original residual projections here. Call $(x,z)$ \emph{exceptional} if $P^*_{xz}>2p^2 L$.

\begin{lemma}\label{lem:exception}
For each left question $z$,
\begin{equation}\label{eq:except}
 \sum_{x:(x,z)\ \mathrm{exceptional}}\mu_x P^*_{xz}\le 2p\mu_z.
\end{equation}
\end{lemma}
\begin{proof}
Use the two-step prediction test with the true guess at $z$. The expected mass of assigned right questions is at most $\mu_z/(pL)$. Compare with the true left labels on just the exceptional set $S_z$ for $z$. The probability of predicting the true answer at $y$ is at least the probability of taking a correct step from $y$ to $z$ with $h_{yz}\le pL$, divided by $pL$. Thus failure of the profit test implies
\[
 \frac{1}{pL}\sum_{x\in S_z}\mu_x P^*_{xz}\le p\left(\mu(S_z)+\frac{\mu_z}{pL}\right).
\]
After multiplication by $pL$, the first term on the right is at most half the sum on the left by exceptionality. This proves \Cref{eq:except}.
\end{proof}

A walk returning to its starting set $A$ loses at most $2p\mu(A)$ to exceptional pairs by summing over its possible endpoints. For walks ending elsewhere, we will first discard a small mass of starting questions inside the current restriction.

\subsection{The scale of a restriction}

We use limiting exponents to avoid losing logarithmic factors in the guarantee. For example, $H=Q^{a+o(1)}$ means $\log_Q H\to a$. At each stage in the proof we may pass to a subsequence to make bounded exponents converge. At a vertex with several children we pass to further subsequences for them successively, preserving the limits already obtained. We only need the three selected moves per vertex and bounded depth. The algorithm itself uses finite instances and rational comparisons throughout.

\begin{definition}\label{def:restriction}
A sequence of restrictions on $X,Y$ is \emph{useful} if correct edges still accepting the true labeling have weight at least $\mu(X)R^{-o(1)}$ and the following hold for some fixed $b\ge1$, $\delta\in\mathbb R$ and $\eta\ge0$, with $Q=R^{1/b}$.
\begin{align}
 \frac{\mu(X)}{\mu(Y)}&=Q^{1-b+o(1)},&
 \max_{y\in Y}\Pr[y\to X]&\le Q^{1-b+o(1)},\label{eq:step}\\
 s\mu(X)&=Q^{1+b+\delta+o(1)},&
 \max_{e,c\ne\bot}|\pi_e^{-1}(c)|&\le Q^{\eta+o(1)}.\label{eq:capacity}
\end{align}
Preimages in \Cref{eq:capacity} are within the current left domains. All retained left questions have $\mu_x\ge1/(sL)$.
\end{definition}

The ratio in \Cref{eq:step} measures how costly it is to assign labels on the right compared with the left. In particular, $p\mu(Y)/\mu(X)=Q^{-1+o(1)}$, whereas $p=Q^{-b}$. The quantity $s\mu(X)$ bounds the number of available left questions up to a factor $L$.

The initial restriction is useful. Its two sides have mass $R^{o(1)}$, and we may take $b=1$, $\delta=\lim\log_R s-2$ and $\eta=\lim\log_R q-1$ after passing to a subsequence. The preimage cap $Lpq$ proves the required upper bound, and the surviving correct weight ensures $Lpq\ge1$. Since $\log_R N\to 11/2$, at the root we have
\begin{equation}\label{eq:root}
 b=1,\qquad \delta+\eta=5/2.
\end{equation}

\paragraph{Pruning for the analysis.}
Within a useful restriction, remove the starting questions $x\in X$ for which $\sum_{z\in X:(x,z)\ \mathrm{exceptional}}P^*_{xz}> Q^{1-b-1/2}$. By \Cref{eq:except} their mass is at most $2Q^{-1/2}\mu(X)$. The remaining correct surviving weight $W_0$ is at least $\mu(X)Q^{-o(1)}$. Repeatedly delete questions whose remaining correct incident weight is below $\mu_x W_0/(4\mu(X))$ on the left or $\mu_y W_0/(4\mu(Y))$ on the right. The two sides together lose at most $W_0/2$. Call the remaining edges \emph{good}. At questions incident to good edges a step is good with probability at least $Q^{-o(1)}$ on the left and $Q^{1-b-o(1)}$ on the right. These deletions are only for analysis and are performed anew in each restriction.

\begin{definition}\label{def:state}
A state on $A$ with lists $I_x$ is \emph{useful} with parameters $(d,\ell)$ if $\mu(A)/\mu(X)=Q^{-d+o(1)}$, $\max_{x\in A}|I_x|\le Q^{\ell+o(1)}$, and the set $A^*$ of $x\in A$ incident to good edges with $a_x^*\in I_x$ has mass at least $\mu(A)Q^{-o(1)}$.
\end{definition}

Here $d,\ell\ge0$, and $\ell$ can be any valid upper bound. The next lemma explains the role of the two-step test in obtaining useful states.

\begin{lemma}[Guessing]\label{lem:guess}
Consider the guessing procedure of \Cref{sec:search} with $A,I_x,T,Z$. Let $U_{xz}$ count a selected family of paths in $W_{xz}$ on good edges and nonexceptional pairs, with $a_x^*\in I_x$ and the true middle label having at most $G$ preimages in $I_x$ on the first edge. If, for some $H\ge\mu(A)/R$,
\[
 \sum_{x\in A,z\in Z}\mu_xU_{xz}\ge H Q^{-o(1)}
 \quad\text{and}\quad
 \sum_{x\in A,z\in Z}\mu_xW_{xz}\le H Q^{o(1)},
\]
then some guess produces a useful state of mass at least $H Q^{-o(1)}/(p^2|Z|)$ and list sizes at most $GQ^{o(1)}$.
\end{lemma}
\begin{proof}
Because $A$ is nonempty, $\mu(A)\ge1/(sL)$. Probabilities $W_{xz}<(2N)^{-8}$ contribute at most $s(2N)^{-8}$ in total, which is negligible. Some dyadic bin of $W_{xz}$ retains selected weight at least $H Q^{-o(1)}$, since $\log N=Q^{o(1)}$. Within that bin retain for analysis just the pairs with $U_{xz}\ge\tau W_{xz}$. A dyadic $\tau=Q^{-o(1)}$ retains at least half of the selected weight, by comparing the two sums in the hypothesis.

Count the mass of a collection of pairs by adding $\mu_x$ once per pair $(x,z)$. Since $U_{xz}\le 2p^2 L$, the retained pairs have mass at least $H Q^{-o(1)}/p^2$. They also form at least a $Q^{-o(1)}$ fraction of the entire bin by mass, as the $W_{xz}$ in the bin differ by at most a factor of two. Discard endpoints $z$ whose retained fraction is below half the aggregate fraction. This loses at most half the retained mass. Some remaining $z$ therefore has support of mass at least $H Q^{-o(1)}/(p^2|Z|)$. For the true guess at this $z$, every retained pair keeps the true left answer. The size bound follows from $G/\tau$ in the guessing procedure.
\end{proof}

\begin{lemma}[Initialization]\label{lem:init}
In every useful restriction, some initial guess produces a useful state with $d\le\delta$ and $\ell\le\eta$. In particular, $\delta\ge0$.
\end{lemma}
\begin{proof}
Take $A=Z=X$, $T=Y$ and the full current domains. Set $H=\mu(X)Q^{1-b}$. Two good steps have weight at least $H Q^{-o(1)}$ by the good-edge degree bounds and the mass incident to good edges. Exceptional pairs cost at most $2p\mu(X)=2H/Q$. All walks from $X$ via $Y$ back to $X$ have weight at most $H Q^{o(1)}$ by \Cref{eq:step}. Apply \Cref{lem:guess} using the current preimage cap. Since $|X|\le sL\mu(X)$, the mass of the resulting state relative to $\mu(X)$ is at least
\[
 \frac{Q^{1-b-o(1)}}{p^2|X|}\ \ge\ \frac{Q^{1+b-o(1)}}{s\mu(X)}=Q^{-\delta-o(1)}.\qedhere
\]
\end{proof}

\subsection{How the three moves change the parameters}

The two moves within a restriction trade off mass and list size. The restart converts progress on both quantities into a new restriction. The same comparison with the original walk governs all three moves.

\begin{lemma}[Transitions]\label{lem:trans}
At any useful state with another move available, there exist $t,r,v\ge0$ with
\begin{equation}\label{eq:rules}
 t+r\le d,\qquad v\le\ell,\qquad v\ge1-t,\qquad v\ge\min(1,b-r)
\end{equation}
for which the search produces useful states with the following bounds.
\[
\begin{array}{lcc}
\toprule
\text{Move}&\text{Upper bound on new }d&\text{Upper bound on new }\ell\\
\midrule
\text{Propagate}&d-t-r&\eta+v\\
\text{Guess if }t<1&\delta+t&\ell-v\\
\text{Guess if }t\ge1&\delta+t+r&\ell-v\\
\bottomrule
\end{array}
\]
Moreover, if $t<1$, the restart gives a useful restriction with
\begin{equation}\label{eq:restart}
 b'=\frac b{1-t},\qquad \delta'=\frac{\delta-d+t}{1-t},\qquad
 \eta'=\frac{\ell-v}{1-t}.
\end{equation}
\end{lemma}
\begin{proof}
We will choose two groups of good edges. The first goes from $A^*$ to the right. The second goes from the right back into $X$. For each group we keep a single bin for the probability of reaching the set on the opposite side. A probability below $(2N)^{-8}$ accounts for total weight at most $(2N)^{-8}$ by summing over the starting law $\mu$. This is negligible compared with $\mu(A)Q^{-o(1)}$, since $\mu(A)\ge1/(sL)$ and $Q$ is a fixed positive power of $R$.

\paragraph{The first group of edges.}
Among good edges from $A^*$ select dyadic bins for $\theta_y=\Pr[y\to A]$ and $m_e=|I_x\cap\pi_e^{-1}(b_y^*)|$, where $b_y^*$ is the true answer and $\pi_e$ uses the current restrictions. The total weight of good edges from $A^*$ is at least $\mu(A)Q^{-o(1)}$. There are $O(\log^2(2N))=Q^{o(1)}$ bin pairs, so some pair retains weight at least $\mu(A)Q^{-o(1)}$. Write their upper endpoints as $\theta=Q^{1-b-t+o(1)}$ and $G=Q^{\ell-v+o(1)}$. These limiting exponents exist after taking a subsequence, since all chosen endpoints lie between $(2N)^{-9}$ and $2N$. The bound on $\Pr[y\to X]$ gives $t\ge0$, and $1\le m_e\le |I_x|$ gives $0\le v\le\ell$. Let $T$ consist of all $y\in Y$ in the $\theta$ bin. The algorithm enumerates $G$ without knowing which edges contribute to that bin of $m_e$. Since the selected weight is at most $\sum_{y\in T}\mu_y\theta_y\le\mu(A)$, we obtain $\mu(T)=\mu(A)Q^{b-1+t+o(1)}$.

Let $T^*$ be those $y$ where the probability of traversing a selected edge is at least half its average on $T$ with respect to $\mu$. The average is at least $\theta Q^{-o(1)}$ and every probability is at most $\theta$. Hence $\mu(T^*)\ge\mu(T)Q^{-o(1)}$ and the first group over $T^*$ still has weight at least $\mu(A)Q^{-o(1)}$. All $y\in T^*$ are incident to good edges. The algorithm does not know $T^*$.

Uniform answers from the nonempty $I_x$ against the true right answers on $T$ satisfy expected weight at least $\mu(A)Q^{-v-o(1)}$, since $m_e>G/2$ on selected edges. Failure bounds this by $p(\mu(A)+\mu(T))$, giving $v\ge1-t$ because $p(\mu(A)+\mu(T))\le\mu(A)Q^{t-1+o(1)}$. For each $y\in T$, score a label by the sum of $w_e/\mu_y$ times its number of preimages in $I_x$ over edges from $A$. Keep the right list $J_y$ of labels scoring at least $\tau\theta G$. On $T^*$ the first group contributes at least $\theta Q^{-o(1)}G/2$ to the score of the true answer. Some dyadic $\tau=Q^{-o(1)}$ thus retains these answers throughout $T^*$. The sum of scores at $y$ is at most $\theta\max_x|I_x|$, so $|J_y|\le Q^{v+o(1)}$.

\paragraph{The second group and propagation.}
On good edges from $T^*$ choose a dyadic bin for $\phi_z=\Pr[z\to T]$ of upper endpoint $\phi=Q^{-r+o(1)}$ retaining weight at least $\mu(T)Q^{1-b-o(1)}$. Let $C$ be all left questions of $X$ in this bin. The total weight between $C$ and $T$ is at most $\mu(T)Q^{1-b+o(1)}$ by the step bound into $X$. Thus $\mu(C)=\mu(A)Q^{t+r+o(1)}$ and $t+r\le d$. Uniform answers from nonempty $J_y$ against true left answers on $C$ satisfy expected weight at least $\mu(T)Q^{1-b-v-o(1)}$. By failure this is at most $p(\mu(T)+\mu(C))$. Dividing by $\mu(T)Q^{1-b}$ gives
\[
 Q^{-v-o(1)}\le Q^{-1}+Q^{r-b+o(1)},\qquad\text{so}\qquad v\ge\min(1,b-r).
\]

At $z\in C$, the algorithm retains a label if the step probability of reaching $T$ with a prediction in the corresponding right list is at least $\tau'\phi$. The second group carries weight at least $\mu(C)\phi Q^{-o(1)}$, and at each $z$ its conditional probability is at most $\phi$. By the same averaging as for $T^*$, some dyadic $\tau'=Q^{-o(1)}$ thus retains the true label on questions incident to this group of relative mass at least $Q^{-o(1)}$. At each $z$ the sum of these scores is at most $\phi Q^{\eta+v+o(1)}$ because the preimage cap holds separately on every edge. Dividing by $\tau'\phi$ bounds every new list by $Q^{\eta+v+o(1)}$. Together with the bound on $\mu(C)$ this proves the propagation rule.

\paragraph{Guessing.}
When $t<1$ use $Z=A$ and take both steps through the first group with middle question in $T^*$. By reversing the first step their total mass is at least $\mu(T) \theta^2 Q^{-o(1)}=\mu(A)Q^{1-b-t-o(1)}$. All walks via $T$ back to $A$ have total mass at most $\mu(A)\theta$. Exceptional pairs cost at most $2p\mu(A)$ by \Cref{eq:except}, negligible since $t<1$. \Cref{lem:guess} applies with $H=\mu(A)Q^{1-b-t}$ and the chosen $G$. The support mass relative to $\mu(X)$ is at least $H Q^{-o(1)}/(p^2sL\mu(A)\mu(X))=Q^{-\delta-t-o(1)}$, since $|A|\le sL\mu(A)$.

When $t\ge1$ use $Z=C$, with the first edge from the first group and the second edge from the second group. Their total mass is at least $\theta Q^{-o(1)}$ times the weight of the second group by reversing the first step. This is at least $\mu(A)Q^{1-b-o(1)}$. The upper bound for all paths through $T$ to $C$ is $\mu(A)Q^{1-b+o(1)}$. Exceptional pairs cost at most $\mu(A)Q^{1-b-1/2}$ by the pruning specific to this restriction. Apply \Cref{lem:guess} with $H=\mu(A)Q^{1-b}$. Since $|C|\le sL\mu(C)$, the mass of the new support relative to $\mu(X)$ is at least
\[
 \frac{\mu(A)Q^{1-b-o(1)}}{p^2 sL\mu(C)\mu(X)}
 =Q^{-\delta-t-r-o(1)}.
\]
In both cases the preimage condition holds by the choice of the first group, so the list exponent is at most $\ell-v$.

\paragraph{Restarting the search.}
For $t<1$ take $X'=A$, $Y'=T$. Use the domains $I_x$ and delete any output whose preimage in that domain exceeds $G$ on the edge in question. The first group survives with correct weight at least $\mu(A)Q^{-o(1)}$. The step bound and the mass ratio are both controlled by $\theta$. With $Q'=Q^{1-t}$ we have $R=(Q')^{b'}$, $\theta=(Q')^{1-b'+o(1)}$, $s\mu(A)=Q^{1+b+\delta-d+o(1)}$ and $G=Q^{\ell-v+o(1)}$. This gives \Cref{eq:restart}. All weights and step probabilities continue to use the original residual game. In particular, \Cref{eq:except} still applies. The new restriction prunes its own exceptional starting questions for analysis, without assuming that the previous threshold works.
\end{proof}

\section{The finite induction for Label Cover}\label{sec:certificate}

We now eliminate the graph from the argument. Inside a useful restriction, each step of \Cref{lem:trans} must produce both the propagation state and the appropriate guessing state. If $t<1$, it must also allow the restart. We use the first two requirements to lower bound the list sizes necessary for a search to fail. The third lets us strengthen these bounds after we have ruled out failure for other parameters.

\paragraph{The statements to be proved in order.}
Use the triples $(M,B,K)$ of \Cref{tab:cert}. Here $M$ is a grid denominator, independent of the input size. Row $j$ asserts that a failed search with $j(320+2)$ further steps cannot have a useful restriction before initialization with
\begin{equation}\label{eq:row}
 b\ge B/1000,\qquad \delta+\eta\le K/1000.
\end{equation}
In the proof of a row, at most 320 moves within that restriction are used after the initial guess. A restart from any of those states leaves at least $(j-1)(320+2)$ steps in the new restriction. Thus we may invoke any earlier row there. For the first row we ignore the restart entirely.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrr@{\qquad\qquad}rrrr@{}}
\toprule
$j$&$M$&$B$&$K$&$j$&$M$&$B$&$K$\\
\midrule
1&100&1000&2330&14&250&1020&2492\\
2&100&2000&3000&15&250&1020&2500\\
3&100&1500&2750&16&250&1000&2480\\
4&150&1300&2660&17&300&1010&2500\\
5&150&1200&2600&18&300&1000&2490\\
6&150&1100&2500&19&200&1500&2820\\
7&150&1000&2420&20&200&1400&2740\\
8&200&1100&2560&21&200&1300&2690\\
9&200&1000&2460&22&200&1200&2620\\
10&200&1040&2500&23&250&1060&2540\\
11&200&1040&2510&24&300&1020&2510\\
12&200&1000&2470&25&400&1000&2495\\
13&250&1040&2520&26&500&1000&2500\\
\bottomrule
\end{tabular}
\caption{The induction, read down the left half and then down the right half. Row 2, for example, rules out $b\ge2$ and $\delta+\eta\le3$ together. Row 26 reaches the original game.}\label{tab:cert}
\end{table}

\subsection{Rounding the transitions}

Fix a row and assume all preceding rows. Put $A_0=\lfloor MB/1000\rfloor$ and $S=MK/1000+1$, an integer in each row. By \Cref{lem:init}, $\delta,\eta\ge0$. Hence $\lceil M\delta\rceil+\lceil M\eta\rceil\le S$ under \Cref{eq:row}. For an interval $[l,u]\subseteq[0,S]$ of possible integers $\lceil M\delta\rceil$, set $D=u$ and $E=S-l$. It suffices to rule out the larger rectangle $M\delta\le D$, $M\eta\le E$ with $Mb\ge A_0$.

Set $n=D+A_0+M+\lfloor M/2\rfloor$. The index $n$ will absorb the entire tail of large $d$. Starting with $f_0(i)=0$ for $0\le i\le n$, we compute nonincreasing integer vectors. The invariant for $f_h$ is
\begin{quote}
If a useful state can undergo $h$ further moves within the current restriction, with the depth reserved for earlier rows still available after any restart, then $Md\le i$ implies $M\ell\ge f_h(i)$.
\end{quote}
Always put $f_h(n)=0$, using this trivial bound also at larger arguments. We give the step from $f=f_h$ to $f_{h+1}$. Fix $i=\lceil Md\rceil<n$.

\paragraph{When the guess can use $A$ itself.}
For $t<1$ put $k=\lfloor Mt\rfloor$, so $0\le k\le i$ and $k<M$. The guessing state in \Cref{lem:trans} gives $M(\ell-v)\ge f(D+k+1)$. The propagation state implies $Mv\ge f(i-k)-E$. We can strengthen this last bound when $v$ is small, since $v<1$ implies $r\ge b-v$.

For $0\le j\le n$ let $w(j)$ be the least integer $0\le w<M$ with
\[
 j-A_0+w\ge0\qquad\text{and}\qquad E+w\ge f(j-A_0+w),
\]
using $M$ if no such integer exists. Set $W(j)=\max\{w(j)-1,f(j)-E\}$. If $\lceil Mv\rceil<M$, the propagation state has support exponent at most $(i-k-A_0+\lceil Mv\rceil)/M$. Since this exponent is nonnegative, $\lceil Mv\rceil$ satisfies both inequalities defining $w(i-k)$. For larger $\lceil Mv\rceil$ the inequality $\lceil Mv\rceil\ge w(i-k)$ is automatic. Together with $v\ge1-t$, this gives $Mv\ge\max\{M-k-1,W(i-k)\}$.

For each earlier row $(M',B',K')$ with $1000 A_0\ge B'(M-k)$, \Cref{eq:restart} gives $b'\ge B'/1000$. The earlier row therefore forces $\delta'+\eta'>K'/1000$. Rearranging gives
\[
\begin{aligned}
 M(\ell-v)&>(1+K'/1000)M(1-t)-M-M\delta+Md\\
 &\ge(1+K'/1000)(M-k-1)-M-D+i-1.
\end{aligned}
\]
Let $P_k$ be the maximum of $\lfloor(1+K'/1000)(M-k-1)\rfloor-M$ over such earlier rows, taking $P_k=-\infty$ if none qualifies. Adding the bounds on $M(\ell-v)$ and $Mv$ shows that $M\ell$ is at least
\begin{equation}\label{eq:smallk}
 H(i,k)=\max\{f(D+k+1),P_k-D+i-1\}+\max\{M-k-1,W(i-k)\}.
\end{equation}

\paragraph{When the guess uses $C$.}
For $t\ge1$ take $k=\lfloor M(t+r)\rfloor$. Then $M\le k\le i$. The guess gives $M(\ell-v)\ge f(\min\{n,D+k+1\})$ and propagation gives $Mv\ge f(i-k)-E$. Also $v\ge\min(1,b-r)$ and $r\le(t+r)-1$. Hence the corresponding lower bound is
\begin{equation}\label{eq:largek}
 H(i,k)=f(\min\{n,D+k+1\})+\max\{0,\min(M,A_0+M-k-1),f(i-k)-E\}.
\end{equation}

Since we want bounds for every $Md\le i$, take the prefix minimum
\[
 f_{h+1}(i)=\min\left\{100000,\ \min_{0\le i'\le i,\ 0\le k\le i'} H(i',k)\right\}\qquad(0\le i<n).
\]
The ceiling and floor inequalities above include $i=0$. The cap can only weaken the bound. This proves the invariant by induction. If $f_h(D)>E$ for some $h\le320$, \Cref{lem:init} gives a contradiction.

\subsection{The exact check}

\begin{proposition}[Computer-assisted]\label{prop:computer}
For every row of \Cref{tab:cert}, the integer interval $[0,S]$ is covered by intervals for which the recurrence above gives $f_h(D)>E$ by depth $h\le320$.
\end{proposition}
\begin{proof}
The file \texttt{verify.cc}, which accompanies this manuscript and is reproduced verbatim in \Cref{app:verify}, performs this finite part of the proof. It uses standard C++17 and requires no input or external libraries. Compile it with \texttt{c++ -O3 -std=c++17 verify.cc -o verify} and run \texttt{./verify}. It prints one line per row of \Cref{tab:cert} and ends with \texttt{Passed 26 rows, 1021 boxes, maximum depth 214.} The array \texttt{rows} gives \Cref{tab:cert}. For every row, \texttt{prior} uses only previous rows to compute $P_k$. The sentinel $-10000$ is dominated by the nonnegative first term in the maximum in \Cref{eq:smallk}, since $i<n<10000$.

For each interval, \texttt{depth} computes $w(j)$ starting at $\min(M,\max(0,A_0-j))$, the first possible index or the fallback $M$. It then evaluates \Cref{eq:smallk,eq:largek} and the prefix minimum. It reports success only on the strict comparison $f_h(D)>E$. Starting at $[0,S]$, \texttt{cover} bisects an uncertified interval into disjoint integer intervals and requires both to pass. An uncertified singleton makes the program fail. Thus the calculation certifies a cover without a monotonicity assumption on the outcome of the test. There are 1,021 successful rectangles over all 26 rows and the largest required depth is 214. The calculation uses integer arithmetic throughout. Nonnegative products in the row and eligibility calculations are at most $2{,}000{,}000$, and each sum forming a candidate for the capped minimum is at most $200{,}000$. Thus signed 32-bit arithmetic suffices.
\end{proof}

\begin{proof}[Proof of \Cref{thm:lc}]
By \Cref{prop:computer} and the invariant, the 26 assertions hold successively. Each uses one initialization, at most 320 further moves and room for the restart as specified at the beginning of the induction. The last assertion contradicts \Cref{eq:root}. Thus the sequence in \Cref{lem:sequence} cannot exist, proving the claimed guarantee. The polynomial running time was established in \Cref{sec:search}.
\end{proof}

\section{Decoding a dense subgraph}\label{sec:transfer}

We turn to the converse use of label lists. Suppose an approximation algorithm for Densest $k$-Subgraph has already given us a collection of question-label pairs. How much value can we recover from it? We will show that the total number of selected pairs is enough to control the loss from very long lists under \Cref{eq:graph}. We then pay for the questions we assign as in \Cref{sec:partial}.

Recall that the question graph here is simple and unweighted with $s$ left and $t$ right questions, $u=s+t$, $m$ edges and $d=\min(m/s,m/t)$. All alphabets can be padded to $q$ by adding unused labels. Dummy left labels always reject. No projection maps to a dummy right label.

\begin{proof}[Proof of \Cref{thm:transfer}]
We can round $B$ up to an integer at a cost of at most a factor of two. In the proof write $B$ for this rounded bound and set $F=\lceil\sqrt q/B\rceil$. We still have $BF\le2\sqrt q$, since if $B>\sqrt q$ then $F=1$ and $B\le\sqrt q+1$. For an edge $ij$ call a right label large if more than $F$ left labels project to it on this edge. One candidate solution assigns the left labels uniformly and independently, and chooses the right labels in advance to maximize the expected number of satisfied edges. These choices require only counting preimages. Given these right labels, take best responses on the left to obtain at least the expectation.

Fix a satisfying assignment for the analysis. If its right label is large on at least $m/4$ edges, the candidate above has value at least $F/(4q)$. Indeed, fixing the right labels of the satisfying assignment would already give this expectation. Otherwise more than $3m/4$ edges of that assignment survive when all projections to large labels are deleted. Here deletion means changing the corresponding outputs to $\bot$.

\paragraph{Balancing the questions.}
Put $w=\max(s,t)$, $a=\lceil w/s\rceil$, $b=\lceil w/t\rceil$ and $k=as+bt$. Then $u\le k\le3w\le3u$. Make $a$ copies of each left question-label pair and $b$ copies of each right question-label pair. For each surviving projection $\pi_{ij}(\alpha)=\gamma$, join all copies of $(i,\alpha)$ to all copies of $(j,\gamma)$. This uses only simple unweighted edges. The copies make sure neither side can spend much more than its share of the budget measured in original labels.

Maintain a set of questions already assigned in a second candidate solution, initially empty. Isolate all their label vertices. While the sum of original degrees of assigned questions is less than $m/4$, the surviving edges of the fixed assignment on unassigned questions number at least $m/2$. Using all copies of the corresponding labels and padding to $k$ vertices shows that the approximation gives at least $abm/(2B)$ edges. Discard isolated vertices from its output, and give zero mass to any unused alphabet positions. In the analysis below all counts of selected edges refer to the remaining graph.

Let $p_{i\alpha}$ and $r_{j\gamma}$ denote the fractions of copies selected at the two question-label pairs. Put $x_i=\sum_\alpha p_{i\alpha}$ and $y_j=\sum_\gamma r_{j\gamma}$. We have $\sum_i x_i\le k/a\le3s$ and $\sum_j y_j\le k/b\le3t$. On each underlying edge, the number of selected label edges divided by $ab$ is
\begin{equation}\label{eq:cap}
 w_{ij}=\sum_{\alpha,\gamma:\,\pi_{ij}(\alpha)=\gamma}p_{i\alpha}r_{j\gamma}
 \le\min(x_i,Fy_j).
\end{equation}
The two bounds use the projection property and the preimage cap, respectively.

\paragraph{Controlling long lists.}
Put $T=256\lceil A\rceil FB$. Discard all lists of mass greater than $T$. To bound the loss, put $U_z=\{i:x_i\ge z\}$ and $V_z=\{j:Fy_j\ge z\}$ for $z>0$. Let $U^+=\{i:x_i>T\}$. The lost normalized count on edges incident to $U^+$ is at most
\[
 \int_0^\infty e_G(U_z\cap U^+,V_z)\,dz
 \le \frac{Am}{st}\frac{3s}{T}\,3Ft+3A(s+Ft)\log u .
\]
The integral counts the bound in~\Cref{eq:cap} on each such edge. For the first term of~\Cref{eq:graph} use $|U^+|\le 3s/T$ and $\int|V_z|\,dz\le3Ft$. The second term follows from the same integral and $\int|U_z|\,dz\le3s$. The corresponding loss on the right is at most $9Am/T+3A(s+Ft)\log u$. In total the two main terms are at most $18m/(256B)$, and the errors are at most $12AFm\log u/d$. Since $FB\le2\sqrt q$ and $d\ge256A\sqrt q\log u$, the errors contribute at most $24m/(256B)$. The total loss is therefore at most $m/(4B)$. The surviving normalized count is at least $m/(4B)$.

\paragraph{Paying for the removed questions.}
At each remaining list independently assign each label with probability equal to its selected fraction divided by $T$, leaving the question unassigned with the remaining probability. Let $S$ count newly satisfied edges with both endpoints newly assigned and $Y_0$ be the sum of the original degrees of newly assigned questions. By independence and disjointness of the label events on a question pair,
\[
 \E S\ge\frac{m}{4BT^2},\qquad
 \E Y_0\le\frac{Am}{T}\left(\frac{\sum_i x_i}s+\frac{\sum_j y_j}t\right)\le\frac{6Am}{T}.
\]
Thus $\E S/\E Y_0\ge 1/(24ABT)$. Use \Cref{lem:round} with the actual ratio of expectations to obtain $Y_0>0$ and $S\ge Y_0/(24ABT)$. For arbitrary inputs, simply abandon the current attempt if the normalized edge count after trimming is below $m/(4B)$ or the sum of expected degrees is zero. Otherwise at least one new question is assigned, so there are at most $u$ iterations.

At termination the sum of all $Y_0$ is at least $m/4$. All counted satisfied edges are distinct and remain satisfied when the remaining questions are assigned arbitrarily. The second candidate thus has value at least $1/(96ABT)$. Take the better candidate by evaluating the original projections. Since $T=O_A(\sqrt q)$ and $F/q\ge1/(B\sqrt q)$, this proves the theorem. If the approximation factor is unknown, we may try all integer bounds from $1$ to $\lceil\sqrt q\rceil$ and evaluate the resulting labelings. All the probabilities and comparisons in the construction use rational arithmetic.
\end{proof}

\paragraph{A spectral alternative.}
The same transfer works on any balanced $d$-regular bipartite graph with second singular value $\lambda$ of its biadjacency matrix satisfying $B\lambda\sqrt F=o(d)$. In fact, decomposing the two indicator vectors into their constant and orthogonal parts gives $e_G(U,V)\le d|U||V|/s+\lambda\sqrt{|U||V|}$. In each integral the new error term is at most
\[
 \lambda\int_0^\infty\sqrt{|U_z||V_z|}\,dz\le 3s\lambda\sqrt F
\]
by Cauchy--Schwarz. This is $o(sd/B)$ as required. When $d=M^{c(\beta)+o(1)}$ and $B$ has exponent strictly below the threshold in \Cref{thm:hard}, $\lambda\le d^{1/2+o(1)}$ suffices since $B^2 F\le2B\sqrt q$ and $B\sqrt q$ is smaller than $d$ by a polynomial factor.

\section{Conditional polynomial hardness for Densest \texorpdfstring{$k$}{k}-Subgraph}\label{sec:random}

We specify the source assumption carefully because the graph distribution and the order of quantifiers matter. The reduction must work simultaneously for all projections on a typical graph. We will prove that the graph conditions in \Cref{thm:transfer} hold before any projections are chosen.

\subsection{The semi-random hypothesis}

Fix $2/3<\beta<1$ and write $c=c(\beta)=\beta(1-\beta)/(2-\beta)$. Consider a sequence of feasible parameters with $M=uq\to\infty$, $u=M^{\beta+o(1)}$, $q=M^{1-\beta+o(1)}$ and average degree $D=M^{c+o(1)}$, allowing integer rounding. In the independent-edge model $D$ denotes expected average degree. The sides have sizes $s,t$ with $s+t=u$. Consider any one of the following laws.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each edge is present independently with probability $Du/(2st)$.
\item Each left question independently chooses $Du/(2s)$ distinct right neighbors uniformly.
\item The graph is uniform among simple biregular graphs of the specified side sizes and average degree.
\end{enumerate}
The balanced case $s=t$ suffices if the hypothesis holds there. When $s$ is a constant fraction of $u$, replacing $sq$ by $uq$ leaves the limiting exponents unchanged. For more unequal sizes we state explicitly which parameter defines the prediction.

\begin{hypothesis}[Semi-random Label Cover at $\beta$]\label{hyp:sr}
For one such sequence and graph law, for every sufficiently small fixed $\epsilon>0$, there is no polynomial-time algorithm that, with probability $1-o(1)$ over the graph, distinguishes value one from value at most $M^{-c+\epsilon}$ for all promised choices of projections with alphabet size $q$. In the randomized version, success probability at least $2/3$ is required on each promised instance on a typical graph, over the internal coins of the algorithm.
\end{hypothesis}

This is our precise interpretation of the random-graph clause of the conjecture of \citet{cmmv}. The projections may depend on the entire graph. The assumption for just one law and one sequence suffices. The proof also applies if the source games allow only total projections.

\begin{lemma}\label{lem:typical}
With probability $1-o(1)$ in each of the three models, the degree and edge-count hypotheses of \Cref{thm:transfer} hold with $A=64$.
\end{lemma}
\begin{proof}
Since $c>(1-\beta)/2$, we have $D/(\sqrt q\log u)\to\infty$. In the two models with a fixed edge count $d\ge D/2$, and in the independent-edge model $d=\Theta(D)$ with high probability by concentration of the total number of edges. For independent edges of probability $p=Du/(2st)$, the expected degree on each side is at least $D/2\gg\log u$. Thus Chernoff bounds and a union bound place every degree within a factor two of its expectation. For fixed nonempty $U,V$ with $\mu=p|U||V|$, independence gives $\E\exp(e_G(U,V))\le\exp((e-1)\mu)$. Markov's inequality bounds the probability of exceeding $2\mu+4(|U|+|V|)\log u$ by $u^{-4(|U|+|V|)}$. Sum over at most $u^{i+j}$ pairs of sizes $i,j$ and all $i,j\ge1$. For the independent-edge model $p\le 2m/(st)$ on the event of degree concentration. Thus the two bounds in \Cref{thm:transfer} hold with room to spare. The same argument applies for independent left neighborhoods of fixed size. Each right degree is still binomial, and for any $j$ prescribed neighbors of one left question the probability of their joint inclusion is at most $p^j$, by sampling without replacement. Expanding $\prod_{ij\in U\times V}(1+(e-1)\one[ij\in E])$ therefore gives the same moment bound. We may take $A=64$ throughout.

For the uniform biregular model, $m\ge st/8$ gives the bound immediately. Otherwise, given at most $m/2$ prescribed present edges, the conditional probability of a further edge $ab$ is at most $4m/(st)$. In a graph containing $ab$, switch out $ab$ and a nonprescribed $xy$ and insert the absent edges $ay,xb$. There are at least $m/2-2m^2/(st)\ge m/4$ choices since at most $2(m/s)(m/t)$ edges have $y$ adjacent to $a$ or $x$ adjacent to $b$. On a graph without $ab$ there are at most $(m/s)(m/t)$ inverse switches. Double counting proves the bound for every conditioning of positive probability.

For fixed nonempty $U,V$ of sizes $i,j$, set $z=\lceil32mij/(st)+8(i+j)\log u\rceil$. If $z>m/2$ then $e_G(U,V)\ge z$ would imply $i>s/2$ and $j>t/2$ by biregularity, whence $z>m$, impossible. Otherwise the switching bound gives
\[
 \Pr[e_G(U,V)\ge z]\le \binom{ij}{z}(4m/(st))^z\le (4e/32)^z\le 2^{-z}.
\]
A union bound as above proves~\Cref{eq:graph}.
\end{proof}

\subsection{The loss in the exponent}

\begin{proof}[Proof of \Cref{thm:hard}]
Take an exponent $\xi'$ strictly between $\xi$ and $c-(1-\beta)/2$, chosen rational. The construction gives $n=kq=\Theta(M)$ with $k$ fixed by the side sizes. A claimed approximation has factor at most $B=\lceil n^{\xi'}\rceil$ for large $n$. The hypothesis $\beta>2/3$ gives $c>(1-\beta)/2$, so $d/(\sqrt q\log u)$ diverges on typical graphs. Also $c<1-\beta$, whence $B\le\sqrt q$ eventually. By \Cref{lem:typical}, on a typical graph \Cref{thm:transfer} returns a labeling of value at least $M^{-\xi'-(1-\beta)/2-o(1)}$ on satisfiable instances. This exceeds $M^{-c+\epsilon}$ for a sufficiently small constant $\epsilon>0$. One may compare against $M^{-r}$ for a rational $r$ strictly between $\xi'+(1-\beta)/2$ and $c-\epsilon$. The test accepts only after checking the computed labeling, so it rejects every soundness instance.

For randomized approximations, repeat each call independently $O(\log u)$ times and take the best feasible answer, so the failure probability conditional on each history is at most $1/(5u)$. A union bound over at most $u$ adaptive calls gives success probability at least $4/5$. This contradicts the corresponding semi-random hypothesis.

For the optimum, put $x=2-\beta$. The exponent difference is $7/2-3x/2-2/x$, maximized at $x=2/\sqrt3$ by the arithmetic-geometric mean inequality. This yields the claimed $(7-4\sqrt3)/2$. For each strictly smaller exponent a sufficiently close rational choice of $\beta$ also suffices under the corresponding hypothesis.
\end{proof}

\section{Open questions}

Our worst-case Label Cover exponent $2/11$ exceeds the log-density prediction $3-2\sqrt2$ by $0.010245\ldots$. Is there a polynomial-time algorithm that achieves the log-density exponent on worst-case instances? One specific loss occurs in \Cref{lem:trans} when $t$ reaches one. The exceptional mass bound then ceases to guarantee a useful guess returning to $A$, so we take guesses from the set $C$ of larger mass and lose $r$ in the bound on the support exponent. Would a bound on exceptional paths through the particular intermediate set $T$ remove this loss?

The transfer in \Cref{thm:transfer} raises a different question. At budget $k=\Theta(\sqrt n)$ in its construction, $n=kq$ forces $q=\Theta(\sqrt n)$. The alphabet loss alone is then of order $n^{1/4}$, even with an exact dense-subgraph oracle. Moreover, the random graph at the conjectured degree in this regime need not meet the degree requirement. Can a substantially larger hardness exponent for Densest $k$-Subgraph be derived from Label Cover by controlling how a dense subgraph distributes its vertices among questions? An improved worst-case Label Cover algorithm by itself does not reverse the reduction.

\clearpage
\bibliography{label-cover}

\appendix
\section{The verification program}\label{app:verify}

The following is the file \texttt{verify.cc} used in the proof of \Cref{prop:computer}.
\begin{lstlisting}
// C++17 certificate for the finite induction in the Label Cover manuscript. No inputs.
#include <algorithm>
#include <iostream>
#include <vector>

using std::max;
using std::min;
using std::vector;

struct Row { int M, b, K; };  // A row rules out b_actual >= b/1000, delta+eta <= K/1000.
constexpr Row rows[] = {
    {100,1000,2330}, {100,2000,3000}, {100,1500,2750}, {150,1300,2660},
    {150,1200,2600}, {150,1100,2500}, {150,1000,2420}, {200,1100,2560},
    {200,1000,2460}, {200,1040,2500}, {200,1040,2510}, {200,1000,2470},
    {250,1040,2520}, {250,1020,2492}, {250,1020,2500}, {250,1000,2480},
    {300,1010,2500}, {300,1000,2490}, {200,1500,2820}, {200,1400,2740},
    {200,1300,2690}, {200,1200,2620}, {250,1060,2540}, {300,1020,2510},
    {400,1000,2495}, {500,1000,2500}
};
constexpr int limit = 320;
constexpr int count = sizeof(rows)/sizeof(rows[0]);

// Check the box M*delta <= D, M*eta <= E, M*b_actual >= A.
// A zero denotes failure to certify, never success.
int depth(int M, int A, int D, int E, const vector<int>& prior) {
    const int n = D + A + M + M/2;
    vector<int> f(n+1), g(n+1), wbound(n+1);
    for (int h = 1; h <= limit; ++h) {
        for (int j = 0; j <= n; ++j) {
            int w = min(M, max(0, A-j));
            while (w < M && E+w < f[j-A+w]) ++w;
            wbound[j] = max(w-1, f[j]-E);
        }
        for (int i = 0; i < n; ++i) {
            int z = i ? g[i-1] : 100000;
            for (int k = 0; k <= min(i, M-1); ++k) {
                const int x = max(f[D+k+1], prior[k]-D+i-1);
                z = min(z, x + max(M-k-1, wbound[i-k]));
            }
            for (int k = M; k <= i; ++k) {
                const int v = max({0, min(M, A+M-k-1), f[i-k]-E});
                z = min(z, f[min(n, D+k+1)] + v);
            }
            g[i] = z;
        }
        g[n] = 0;  // The last index represents all larger support exponents.
        if (g[D] > E) return h;
        if (g == f) break;
        f.swap(g);
    }
    return 0;
}

int main() {
    int total = 0, maxdepth = 0;
    for (int j = 0; j < count; ++j) {
        const int M = rows[j].M, b = rows[j].b, K = rows[j].K;
        if (M*K % 1000 != 0 || b < 1000) return 2;
        const int A = M*b/1000, S = M*K/1000 + 1;
        vector<int> prior(M, -10000); // Disabled terms are dominated by f >= 0.
        for (int k = 0; k < M; ++k)
            for (int r = 0; r < j; ++r)
                if (1000*A >= rows[r].b*(M-k))
                    prior[k] = max(prior[k], (rows[r].K+1000)*(M-k-1)/1000-M);
        int boxes = 0, worst = 0;
        // A single rectangle can certify all integral D in an interval.
        auto cover = [&](auto&& self, int lo, int hi) -> bool {
            const int h = depth(M,A,hi,S-lo,prior);
            if (h) {
                ++boxes;
                worst = max(worst,h);
                return true;
            }
            if (lo == hi) {
                std::cerr << "Uncertified row " << j+1 << ", D = " << lo << '\n';
                return false;
            }
            const int mid = (lo+hi)/2;
            return self(self,lo,mid) && self(self,mid+1,hi);
        };
        if (!cover(cover,0,S)) return 1;
        total += boxes;
        maxdepth = max(maxdepth,worst);
        std::cout << j+1 << "  M=" << M << "  b=" << b << "  K=" << K
                  << "  boxes=" << boxes << "  depth=" << worst << std::endl;
    }
    std::cout << "Passed " << count << " rows, " << total
              << " boxes, maximum depth " << maxdepth << ".\n";
}
\end{lstlisting}
\end{document}